\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\title{Formalized Inclusion--Exclusion, Derangements, Stirling Numbers, and Boolean M\"obius Inversion in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 26, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{InclusionExclusion.lean}, namespace \texttt{InclusionExclusion}) establishing the classical enumerative theory of inclusion--exclusion, derangements, Stirling numbers of the second kind, exact surjection counting, and Boolean-lattice M\"obius inversion. Without Mathlib, \texttt{sorry}, \texttt{native\_decide}, or custom axioms, we machine-check: (i) finite list sums over $\mathbb{Z}$ (including Fubini commutativity and bijection reindexing), factorials, binomial identities (Pascal absorption and the Vandermonde-style product rule $\binom{k}{m}\binom{c}{k} = \binom{c}{m}\binom{c-m}{k-m}$), and the exact truncated alternating binomial sum $\sum_{k=0}^{r} (-1)^k \binom{n}{k} = (-1)^r \binom{n-1}{r}$ ($n \ge 1$); (ii) Boolean masks $\mathrm{Fin}\,n \to \mathrm{Bool}$ representing subsets of $\mathrm{Fin}\,n$, proving exact subset counting $|\{A \subseteq B : |A| = k\}| = \binom{|B|}{k}$; (iii) general weighted inclusion--exclusion over $\mathbb{Z}$ in both cardinality-grouped and subset-indexed forms, the union form, the exact-count formula $E_m = \sum_{j=0}^{n-m} (-1)^j \binom{m+j}{m} S_{m+j}$, and the Bonferroni odd/even truncation inequalities for both avoided elements and unions; (iv) complete enumeration of bijections on $\mathrm{Fin}\,n$ (cardinality $n!$), exact fixed-point restriction counting $(n - |I|)!$, the derangement alternating sum $D_n = \sum_{k=0}^{n} (-1)^k \binom{n}{k}(n-k)!$ and division-free factorial form $D_n = \sum_{k=0}^{n} (-1)^k (n!/k!)$, the single-step recurrence $D_{n+1} = (n+1)D_n + (-1)^{n+1}$, the two-step recurrence $D_n = (n-1)(D_{n-1} + D_{n-2})$ ($n \ge 2$), exact agreement with the recursive sequence, parity $D_n \equiv n+1 \pmod{2}$, Bonferroni bounds, rencontres numbers $D_{n,m} = \binom{n}{m}D_{n-m}$, and $\sum_{m=0}^{n} \binom{n}{m} D_{n-m} = n!$; (v) Stirling numbers of the second kind $S(n,k)$, exact surjection enumeration $\mathrm{Surj}(n,k) = \sum_{i=0}^{k} (-1)^i \binom{k}{i}(k-i)^n = k!\,S(n,k)$, the falling-factorial expansion $x^n = \sum_{k=0}^{n} S(n,k)\,x^{\underline{k}}$ over $\mathbb{Z}$, closed forms for $S(n,n)$, $S(n,1)$, $S(n,2)$, and $S(n,n-1)$, positivity, Euler's alternating power-sum identities, and $\sum_{j=0}^{k} \binom{k}{j} j!\,S(n,j) = k^n$; and (vi) the Boolean-lattice zeta and M\"obius functions $\zeta_B, \mu_B$, multiplicativity of $\mu_B$, exact convolution inverse theorems $\mu_B * \zeta_B = \zeta_B * \mu_B = \delta$, downward and upward M\"obius inversion with iff characterizations, and a direct derivation of general inclusion--exclusion from upward Boolean M\"obius inversion. All 55 audited declarations compile under Lean~4.37.1 with zero warnings, zero \texttt{sorry}s, and only standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}).
\end{abstract}


\section{Introduction}
The principle of inclusion--exclusion and its order-theoretic generalization, M\"obius inversion on the Boolean lattice, lie at the heart of enumerative combinatorics \cite{stanley2012,graham1994,comtet1974}. Classical applications include the exact enumeration and recurrence theory of derangements, the evaluation of surjection counts via Stirling numbers of the second kind, and sharp odd/even Bonferroni truncation inequalities that bound the size of an intersection-avoiding set or a union from partial intersection sums.

This paper accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{InclusionExclusion.lean}, namespace \texttt{InclusionExclusion}). Every definition, lemma, and theorem is checked directly by the Lean~4.37.1 kernel \cite{moura2021} using only Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{native\_decide}, and no custom axioms. The complete verification log and \texttt{\#print axioms} audit of 55 declarations are archived in \texttt{anc/verification.log}.

\section{Finite Sums, Binomial Identities, and Truncated Alternating Sums}

We formalize finite integer sums \texttt{listSumInt} over lists and range sums \texttt{sumUpTo r f} $:= \sum_{k=0}^{r} f(k)$, establishing linearity, Fubini commutativity (\texttt{listSumInt\_comm}), indicator evaluation (\texttt{listSumInt\_indicator}), grouping by a bounded statistic (\texttt{listSumInt\_group\_by}), and bijection reindexing (\texttt{listSumInt\_of\_perm\_eq}).

Factorials $n!$ (\texttt{fact}) and binomial coefficients $\binom{n}{k}$ (\texttt{choose}) are defined recursively, and we prove:
\begin{itemize}
\item $\binom{n}{k}\,k!\,(n-k)! = n!$ for $k \le n$ (\texttt{choose\_mul\_fact}), hence $k! \mid n!$ and $n!/k! = \binom{n}{k}(n-k)!$ (\texttt{fact\_div\_fact\_eq});
\item Pascal absorption $(k+1)\binom{n+1}{k+1} = (n+1)\binom{n}{k}$ (\texttt{choose\_absorption});
\item the subset-selection product rule $\binom{k}{m}\binom{c}{k} = \binom{c}{m}\binom{c-m}{k-m}$ for $m \le k$ (\texttt{choose\_mul\_choose\_eq}).
\end{itemize}

Writing \texttt{negOnePow k} for $(-1)^k \in \mathbb{Z}$, Pascal's identity gives a telescoping proof of the key identity underlying both inclusion--exclusion and the Bonferroni inequalities.

\begin{lemma}[Truncated Alternating Binomial Sum]
For every $n \ge 1$ and every $r \in \mathbb{N}$,
\[
\sum_{k=0}^{r} (-1)^k \binom{n}{k} = (-1)^r \binom{n-1}{r}
\qquad (\texttt{alt\_choose\_sum\_trunc}).
\]
Consequently, whenever $n \le r$,
\[
\sum_{k=0}^{r} (-1)^k \binom{n}{k} = \begin{cases} 1 & \text{if } n = 0, \\ 0 & \text{otherwise} \end{cases}
\qquad (\texttt{alt\_choose\_sum\_eq\_delta}).
\]
\end{lemma}
\begin{proof}
For $n = m + 1$, induct on $r$. At $r = 0$, both sides equal $1$. For $r = r' + 1$, adding $(-1)^{r'+1}\binom{m+1}{r'+1} = (-1)^{r'+1}\!\left(\binom{m}{r'} + \binom{m}{r'+1}\right)$ to $(-1)^{r'}\binom{m}{r'}$ cancels the $\binom{m}{r'}$ term and leaves $(-1)^{r'+1}\binom{m}{r'+1}$. When $r \ge n = m + 1$, we have $m < r$ so $\binom{m}{r} = 0$.
\end{proof}

\section{General Inclusion--Exclusion and Bonferroni Inequalities}

Subsets of $\mathrm{Fin}\,n$ are represented by Boolean masks \texttt{Mask n := Fin n -> Bool} with pointwise inclusion \texttt{maskSubset}, cardinality \texttt{maskCard}, and a duplicate-free exhaustive enumeration \texttt{allMasks n} of length $2^n$. By splitting on coordinate~$0$, we prove that the number of subsets $A \subseteq B$ of size $k$ equals $\binom{|B|}{k}$ (\texttt{count\_subsets\_of\_size}), and hence the number of $k$-subsets of $\mathrm{Fin}\,n$ equals $\binom{n}{k}$ (\texttt{count\_allMasks\_of\_size}).

Given a finite list $U$ of elements of type $\alpha$, a family of Boolean predicates $P : \mathrm{Fin}\,n \to \alpha \to \mathrm{Bool}$, and an integer weight $w : \alpha \to \mathbb{Z}$, let $\mathrm{propMask}(P, x)$ be the mask of properties satisfied by $x$, and define:
\begin{align*}
S_k &:= \sum_{\substack{I \subseteq [n] \\ |I| = k}} \sum_{\substack{x \in U \\ I \subseteq \mathrm{propMask}(P, x)}} w(x) & (\texttt{interSumW}), \\
E_m &:= \sum_{\substack{x \in U \\ |\mathrm{propMask}(P, x)| = m}} w(x) & (\texttt{exactSumW}), \\
\mathrm{unionSumW} &:= \sum_{\substack{x \in U \\ |\mathrm{propMask}(P, x)| > 0}} w(x) & (\texttt{unionSumW}),
\end{align*}
writing $E_0 = \texttt{avoidSumW}$. Reversing the order of summation gives $S_k = \sum_{x \in U} w(x)\binom{|\mathrm{propMask}(P, x)|}{k}$ (\texttt{interSumW\_eq\_choose\_sum}).

\begin{theorem}[General Inclusion--Exclusion]
For every finite list $U$, predicate family $P$ of size $n$, and weight function $w : \alpha \to \mathbb{Z}$:
\begin{enumerate}
\item \textbf{Cardinality-Grouped Form:} $E_0 = \sum_{k=0}^{n} (-1)^k S_k$ (\texttt{inclusion\_exclusion\_weighted}).
\item \textbf{Subset-Indexed Form:}
\[
E_0 = \sum_{I \subseteq [n]} (-1)^{|I|} \sum_{\substack{x \in U \\ I \subseteq \mathrm{propMask}(P, x)}} w(x)
\qquad (\texttt{inclusion\_exclusion\_subset}).
\]
\item \textbf{Exact-Count Form:} For every $m \le n$,
\[
E_m = \sum_{j=0}^{n-m} (-1)^j \binom{m+j}{m} S_{m+j}
\qquad (\texttt{inclusion\_exclusion\_exact}).
\]
\item \textbf{Union Form:} For $n \ge 1$, $\mathrm{unionSumW} = \sum_{j=0}^{n-1} (-1)^j S_{j+1}$ (\texttt{inclusion\_exclusion\_union}).
\end{enumerate}
\end{theorem}
\begin{proof}
For~(1), exchanging sums gives $\sum_{k=0}^{r} (-1)^k S_k = \sum_{x \in U} w(x) \sum_{k=0}^{r} (-1)^k \binom{c(x)}{k}$ (\texttt{truncated\_ie\_eq}), where $c(x) = |\mathrm{propMask}(P,x)| \le n$. Setting $r = n$ and applying \texttt{alt\_choose\_sum\_eq\_delta} leaves precisely the elements with $c(x) = 0$. Part~(2) groups \texttt{allMasks n} by \texttt{maskCard}. For~(3), the product rule $\binom{m+j}{m}\binom{c}{m+j} = \binom{c}{m}\binom{c-m}{j}$ factors the inner sum into $\binom{c}{m}\sum_{j=0}^{n-m}(-1)^j\binom{c-m}{j} = \delta_{c,m}$. Part~(4) follows from $S_0 = E_0 + \mathrm{unionSumW}$.
\end{proof}

\begin{theorem}[Bonferroni Truncation Inequalities]
Assume $w(x) \ge 0$ for all $x \in U$. For every truncation order $r \in \mathbb{N}$:
\begin{enumerate}
\item If $r$ is even, $E_0 \le \sum_{k=0}^{r} (-1)^k S_k$ (\texttt{bonferroni\_even\_upper}).
\item If $r$ is odd, $\sum_{k=0}^{r} (-1)^k S_k \le E_0$ (\texttt{bonferroni\_odd\_lower}).
\item For $r \ge 1$ odd, $\mathrm{unionSumW} \le \sum_{j=0}^{r-1} (-1)^j S_{j+1}$ (\texttt{bonferroni\_union\_odd\_upper}).
\item For $r \ge 1$ even, $\sum_{j=0}^{r-1} (-1)^j S_{j+1} \le \mathrm{unionSumW}$ (\texttt{bonferroni\_union\_even\_lower}).
\end{enumerate}
\end{theorem}
\begin{proof}
By \texttt{alt\_choose\_sum\_trunc}, for every $x$ with $c(x) \ge 1$, the truncated alternating binomial sum equals $(-1)^r \binom{c(x)-1}{r}$, which is nonnegative for even $r$ and nonpositive for odd $r$; for $c(x) = 0$ the sum equals~$1$. Multiplying by $w(x) \ge 0$ and summing over $U$ yields~(1) and~(2), and subtracting from $S_0 = E_0 + \mathrm{unionSumW}$ yields~(3) and~(4).
\end{proof}

\section{Permutations and Derangements}

Using a custom core-only embedding \texttt{finSuccAbove} and the recursive constructor \texttt{consPerm}, we build a duplicate-free list \texttt{allPerms n} of all functions $\mathrm{Fin}\,n \to \mathrm{Fin}\,n$ satisfying $f \in \texttt{allPerms n} \iff \mathrm{Function.Injective}\,f$ (\texttt{mem\_allPerms\_iff}) and $|\texttt{allPerms n}| = n!$ (\texttt{length\_allPerms}).

For any mask $I \subseteq \mathrm{Fin}\,n$, an explicit bijection between permutations of the complement $\{i \mid I(i) = \mathrm{false}\}$ and permutations of $\mathrm{Fin}\,n$ fixing every $i$ with $I(i) = \mathrm{true}$ establishes that exactly $(n - |I|)!$ permutations fix all elements of $I$ (\texttt{count\_perms\_fixing\_mask}).

Define the combinatorial derangement count $D_n := \texttt{derangCount n}$ as the number of permutations $f \in \texttt{allPerms n}$ with $f(i) \ne i$ for all $i \in \mathrm{Fin}\,n$. Applying Section~3 to $P(i, f) := (f(i) == i)$ and $w = 1$ gives $S_k = \binom{n}{k}(n - k)!$ (\texttt{derang\_interSum}) and the following complete suite of theorems:

\begin{theorem}[Derangement Formulas, Recurrences, and Properties]
For all $n, r \in \mathbb{N}$:
\begin{enumerate}
\item \textbf{Inclusion--Exclusion Sum:} $D_n = \sum_{k=0}^{n} (-1)^k \binom{n}{k}(n - k)!$ (\texttt{derang\_eq\_ie\_sum}).
\item \textbf{Division-Free Factorial Form:} Since $k! \mid n!$ for all $k \le n$,
\[
D_n = \sum_{k=0}^{n} (-1)^k \frac{n!}{k!} \qquad (\texttt{derang\_eq\_fact\_div\_sum}).
\]
\item \textbf{Single-Step Recurrence:} $D_{n+1} = (n+1)D_n + (-1)^{n+1}$ (\texttt{derang\_step\_recurrence}).
\item \textbf{Two-Step Recurrence:} $D_{n+2} = (n+1)(D_{n+1} + D_n)$ (\texttt{derang\_recurrence\_add2}), equivalently $D_n = (n-1)(D_{n-1} + D_{n-2})$ for $n \ge 2$ (\texttt{derang\_recurrence}), and $D_n$ agrees with the recursive sequence \texttt{derangSeq} (\texttt{derangCount\_eq\_derangSeq}).
\item \textbf{Parity:} $D_n \equiv n + 1 \pmod{2}$ (\texttt{derangCount\_parity}).
\item \textbf{Bonferroni Bounds:} $\sum_{k=0}^{r}(-1)^k \binom{n}{k}(n-k)!$ upper-bounds $D_n$ for even $r$ (\texttt{derang\_bonferroni\_even\_upper}) and lower-bounds $D_n$ for odd $r$ (\texttt{derang\_bonferroni\_odd\_lower}).
\item \textbf{Rencontres Numbers and Partition Identity:} For $m \le n$, the number of permutations in $S_n$ with exactly $m$ fixed points is $\binom{n}{m} D_{n-m}$ (\texttt{rencontres\_count}), and $\sum_{m=0}^{n} \binom{n}{m} D_{n-m} = n!$ (\texttt{sum\_choose\_derang\_eq\_fact}).
\end{enumerate}
\end{theorem}
\begin{proof}
Part~(1) is \texttt{inclusion\_exclusion\_weighted} combined with \texttt{derang\_interSum}; (2) substitutes \texttt{fact\_div\_fact\_eq}. For~(3), splitting off $k = n + 1$ gives $(-1)^{n+1}$, and for $k \le n$ the identity $\binom{n+1}{k}(n+1-k)! = (n+1)\binom{n}{k}(n-k)!$ factors out $(n+1)$. Part~(4) eliminates $(-1)^{n+1}$ between \texttt{derang\_step\_recurrence} at $n+1$ and $n$. Part~(5) follows by induction from~(3). Part~(6) specializes Section~3, and (7) applies \texttt{inclusion\_exclusion\_exact} together with \texttt{choose\_mul\_choose\_eq} and groups \texttt{allPerms n} by fixed-point count.
\end{proof}

\section{Stirling Numbers of the Second Kind and Exact Surjection Counting}

We define Stirling numbers of the second kind $S(n, k)$ (\texttt{stirling2}) by $S(0,0) = 1$, $S(0,k+1) = S(n+1,0) = 0$, and $S(n+1, k+1) = (k+1)S(n, k+1) + S(n, k)$. We prove the basic identities $S(n,n) = 1$ (\texttt{stirling2\_self}), $S(n,k) = 0$ for $n < k$ (\texttt{stirling2\_eq\_zero\_of\_lt}), $S(n,1) = 1$ ($n \ge 1$), $S(n,2) = 2^{n-1} - 1$ ($n \ge 1$, \texttt{stirling2\_two}), $S(n,n-1) = \binom{n}{2}$ ($n \ge 1$, \texttt{stirling2\_n\_sub\_one}), and strict positivity $S(n,k) > 0$ for $1 \le k \le n$ (\texttt{stirling2\_pos}).

Defining the falling factorial $x^{\underline{k}} = x(x-1)\cdots(x-k+1)$ over $\mathbb{Z}$ (\texttt{fallingFact}), induction using $x^{\underline{k}} x = x^{\underline{k+1}} + k x^{\underline{k}}$ proves the classical expansion
\[
x^n = \sum_{k=0}^{n} S(n, k)\, x^{\underline{k}}
\qquad (\texttt{pow\_eq\_sum\_stirling2\_falling})
\]
for all $x \in \mathbb{Z}$ and $n \in \mathbb{N}$.

We construct a duplicate-free list \texttt{allFuns n k} of all functions $\mathrm{Fin}\,n \to \mathrm{Fin}\,k$ of length $k^n$, and define the combinatorial surjection count $\mathrm{Surj}(n, k) := \texttt{surjCount n k}$. By induction on $n$, exactly $(k - |I|)^n$ functions avoid every value in $I \subseteq \mathrm{Fin}\,k$ (\texttt{count\_funs\_avoiding\_mask}).

\begin{theorem}[Exact Surjection Counting and Stirling Identities]
For all $n, k \in \mathbb{N}$:
\begin{enumerate}
\item \textbf{Inclusion--Exclusion Formula:}
\[
\mathrm{Surj}(n, k) = \sum_{i=0}^{k} (-1)^i \binom{k}{i} (k - i)^n
\qquad (\texttt{surjCount\_eq\_ie\_sum}).
\]
\item \textbf{Recurrence:} Writing \texttt{surjSum n k} for the right-hand side of~(1),
\[
\texttt{surjSum}\,(n+1)\,(k+1) = (k+1)\bigl(\texttt{surjSum}\,n\,(k+1) + \texttt{surjSum}\,n\,k\bigr)
\qquad (\texttt{surjSum\_recurrence}).
\]
\item \textbf{Exact Stirling Relation:} $\mathrm{Surj}(n, k) = k!\,S(n, k)$ (\texttt{surjCount\_eq\_fact\_mul\_stirling2}), hence
\[
k!\,S(n, k) = \sum_{i=0}^{k} (-1)^i \binom{k}{i} (k - i)^n
\qquad (\texttt{fact\_mul\_stirling2\_eq\_sum}).
\]
\item \textbf{Euler's Alternating Power-Sum Identities:} The sum $\sum_{i=0}^{k}(-1)^i\binom{k}{i}(k-i)^n$ vanishes for $n < k$ (\texttt{euler\_alt\_pow\_sum\_zero}) and equals $k!$ for $n = k$ (\texttt{euler\_alt\_pow\_sum\_self}). In particular, $\mathrm{Surj}(n, k) = 0$ for $n < k$ (\texttt{surjCount\_eq\_zero\_of\_lt}) and $\mathrm{Surj}(n, n) = n!$ (\texttt{surjCount\_self}).
\item \textbf{Image-Size Partition:} $\sum_{j=0}^{k} \binom{k}{j}\,j!\,S(n, j) = k^n$ (\texttt{sum\_choose\_fact\_stirling2\_eq\_pow}).
\end{enumerate}
\end{theorem}
\begin{proof}
Part~(1) applies \texttt{inclusion\_exclusion\_weighted} to \texttt{allFuns n k} with property ``$j$ is missed by $f$''. For~(2), writing $(k+1-i)^{n+1} = (k+1)(k+1-i)^n - i(k+1-i)^n$, shifting $i = j + 1$ in the second sum, and applying \texttt{choose\_absorption} recovers $(k+1)\,\texttt{surjSum}\,n\,k$. Part~(3) follows immediately by induction on $n$ since both sides satisfy the same recurrence and base cases. Parts~(4) follow from $S(n,k) = 0$ ($n < k$) and $S(n,n) = 1$. Part~(5) specializes \texttt{pow\_eq\_sum\_stirling2\_falling} to $x = k$ using $k^{\underline{j}} = \binom{k}{j} j!$.
\end{proof}

\section{Boolean-Lattice M\"obius Inversion}

On the Boolean lattice $B_n = (\mathrm{Mask}\,n, \subseteq)$, define the zeta and M\"obius functions
\[
\zeta_B(A, B) := \begin{cases} 1 & \text{if } A \subseteq B, \\ 0 & \text{otherwise,} \end{cases}
\qquad
\mu_B(A, B) := \begin{cases} (-1)^{|B|-|A|} & \text{if } A \subseteq B, \\ 0 & \text{otherwise,} \end{cases}
\]
(\texttt{zetaB}, \texttt{muB}), together with the one-coordinate factor $\mu_1(a, b)$ (\texttt{mu1}) taking values $1$ for $(0,0),(1,1)$, $-1$ for $(0,1)$, and $0$ for $(1,0)$.

\begin{theorem}[Boolean-Lattice M\"obius Inversion]
For all $n \in \mathbb{N}$:
\begin{enumerate}
\item \textbf{Multiplicativity:} $\mu_B(a{::}A, b{::}B) = \mu_1(a, b)\,\mu_B(A, B)$ (\texttt{muB\_cons}).
\item \textbf{Matrix Inverse Identities:} For all $A, C \in \mathrm{Mask}\,n$,
\begin{align*}
\sum_{B \subseteq [n]} \mu_B(A, B)\,\zeta_B(B, C) &= \delta_{A,C}
\qquad (\texttt{sum\_muB\_zetaB}), \\
\sum_{B \subseteq [n]} \zeta_B(A, B)\,\mu_B(B, C) &= \delta_{A,C}
\qquad (\texttt{sum\_zetaB\_muB}).
\end{align*}
\item \textbf{Downward M\"obius Inversion:} For all $f, g : \mathrm{Mask}\,n \to \mathbb{Z}$ (\texttt{mobius\_inversion\_down\_iff}),
\begin{align*}
\forall B,\; g(B) &= \sum_{A \subseteq B} f(A) \\
&\iff
\forall B,\; f(B) = \sum_{A \subseteq B} (-1)^{|B|-|A|} g(A).
\end{align*}
\item \textbf{Upward M\"obius Inversion:} For all $f, g : \mathrm{Mask}\,n \to \mathbb{Z}$ (\texttt{mobius\_inversion\_up\_iff}),
\begin{align*}
\forall A,\; g(A) &= \sum_{B \supseteq A} f(B) \\
&\iff
\forall A,\; f(A) = \sum_{B \supseteq A} (-1)^{|B|-|A|} g(B).
\end{align*}
\item \textbf{Inclusion--Exclusion as a Corollary:} Applying upward M\"obius inversion to $f(B) := \sum_{x \in U,\, \mathrm{propMask}(P,x)=B} w(x)$ at $A = \emptyset$ directly recovers \texttt{inclusion\_exclusion\_subset} (\texttt{ie\_from\_mobius\_up}).
\end{enumerate}
\end{theorem}
\begin{proof}
Part~(1) checks the four cases of $(a, b) \in \mathrm{Bool}^2$. Part~(2) proceeds by induction on $n$, splitting the sum over $B \subseteq [n+1]$ by $B(0) \in \{\mathrm{false}, \mathrm{true}\}$ and factoring out the one-coordinate matrix product using~(1). Parts~(3) and~(4) substitute the hypothesis, swap sums via \texttt{listSumInt\_comm}, apply~(2), and collapse with \texttt{listSumInt\_indicator}. Part~(5) checks $g(A) = \sum_{B \supseteq A} f(B) = \sum_{x \in U,\, A \subseteq \mathrm{propMask}(P,x)} w(x)$ and evaluates~(4) at $A = \emptyset$.
\end{proof}

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{InclusionExclusion.lean} (2{,}539 lines, 113{,}524 bytes) were verified by Lean~4.37.1 with exit code~0, zero warnings, zero errors, zero \texttt{sorry}s, zero \texttt{native\_decide}, and zero custom axioms. Every single one of the 55 audited \texttt{\#print axioms} declarations depends exclusively on the standard Lean axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. Table~\ref{tab:axioms} lists a representative subset; the complete 55-declaration verification transcript is archived in \texttt{anc/verification.log}.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Fubini commutativity & \texttt{listSumInt\_comm} & \texttt{propext, Classical.choice, Quot.sound} \\
Bijection reindexing & \texttt{listSumInt\_of\_perm\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
Binomial factorial identity & \texttt{choose\_mul\_fact} & \texttt{propext, Classical.choice, Quot.sound} \\
Exact factorial quotient & \texttt{fact\_div\_fact\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
Pascal absorption & \texttt{choose\_absorption} & \texttt{propext, Classical.choice, Quot.sound} \\
Truncated alt.\ binomial sum & \texttt{alt\_choose\_sum\_trunc} & \texttt{propext, Classical.choice, Quot.sound} \\
Subset count $\binom{|B|}{k}$ & \texttt{count\_subsets\_of\_size} & \texttt{propext, Classical.choice, Quot.sound} \\
IE (cardinality-grouped) & \texttt{inclusion\_exclusion\_weighted} & \texttt{propext, Classical.choice, Quot.sound} \\
IE (subset-indexed) & \texttt{inclusion\_exclusion\_subset} & \texttt{propext, Classical.choice, Quot.sound} \\
IE (exact count $E_m$) & \texttt{inclusion\_exclusion\_exact} & \texttt{propext, Classical.choice, Quot.sound} \\
IE (union form) & \texttt{inclusion\_exclusion\_union} & \texttt{propext, Classical.choice, Quot.sound} \\
Bonferroni even upper ($E_0$) & \texttt{bonferroni\_even\_upper} & \texttt{propext, Classical.choice, Quot.sound} \\
Bonferroni odd lower ($E_0$) & \texttt{bonferroni\_odd\_lower} & \texttt{propext, Classical.choice, Quot.sound} \\
Bonferroni union odd upper & \texttt{bonferroni\_union\_odd\_upper} & \texttt{propext, Classical.choice, Quot.sound} \\
Bonferroni union even lower & \texttt{bonferroni\_union\_even\_lower} & \texttt{propext, Classical.choice, Quot.sound} \\
Permutation count $n!$ & \texttt{length\_allPerms} & \texttt{propext, Classical.choice, Quot.sound} \\
Fixed-point mask count $(n-|I|)!$ & \texttt{count\_perms\_fixing\_mask} & \texttt{propext, Classical.choice, Quot.sound} \\
Derangement IE sum & \texttt{derang\_eq\_ie\_sum} & \texttt{propext, Classical.choice, Quot.sound} \\
Derangement div.-free $n!/k!$ & \texttt{derang\_eq\_fact\_div\_sum} & \texttt{propext, Classical.choice, Quot.sound} \\
One-step recurrence & \texttt{derang\_step\_recurrence} & \texttt{propext, Classical.choice, Quot.sound} \\
Two-step recurrence ($n \ge 2$) & \texttt{derang\_recurrence} & \texttt{propext, Classical.choice, Quot.sound} \\
Rencontres numbers & \texttt{rencontres\_count} & \texttt{propext, Classical.choice, Quot.sound} \\
Fixed-point partition $\sum \binom{n}{m}D_{n-m}$ & \texttt{sum\_choose\_derang\_eq\_fact} & \texttt{propext, Classical.choice, Quot.sound} \\
Stirling $S(n,2) = 2^{n-1}-1$ & \texttt{stirling2\_two} & \texttt{propext, Classical.choice, Quot.sound} \\
Falling-factorial expansion & \texttt{pow\_eq\_sum\_stirling2\_falling} & \texttt{propext, Classical.choice, Quot.sound} \\
Surjection IE sum & \texttt{surjCount\_eq\_ie\_sum} & \texttt{propext, Classical.choice, Quot.sound} \\
$\mathrm{Surj}(n,k) = k!\,S(n,k)$ & \texttt{surjCount\_eq\_fact\_mul\_stirling2} & \texttt{propext, Classical.choice, Quot.sound} \\
Euler alt.\ power sum ($n<k$) & \texttt{euler\_alt\_pow\_sum\_zero} & \texttt{propext, Classical.choice, Quot.sound} \\
Image-size partition $= k^n$ & \texttt{sum\_choose\_fact\_stirling2\_eq\_pow} & \texttt{propext, Classical.choice, Quot.sound} \\
Multiplicativity of $\mu_B$ & \texttt{muB\_cons} & \texttt{propext, Classical.choice, Quot.sound} \\
Inverse $\mu_B * \zeta_B = \delta$ & \texttt{sum\_muB\_zetaB} & \texttt{propext, Classical.choice, Quot.sound} \\
Inverse $\zeta_B * \mu_B = \delta$ & \texttt{sum\_zetaB\_muB} & \texttt{propext, Classical.choice, Quot.sound} \\
Downward M\"obius inversion (iff) & \texttt{mobius\_inversion\_down\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Upward M\"obius inversion (iff) & \texttt{mobius\_inversion\_up\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
IE from upward M\"obius & \texttt{ie\_from\_mobius\_up} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Selected entries from the Lean~4.37.1 kernel axiom audit of \texttt{InclusionExclusion.lean} (namespace \texttt{InclusionExclusion}; full 55-declaration log in \texttt{anc/verification.log}).}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}).

\end{document}